\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}

\newcommand{\R}{\mathbb R}
\newcommand{\dd}{\mathrm d}
\allowdisplaybreaks
\title{Uniform threshold renormalization and the first spectral variation of the sinh--Gordon two-particle form factor}
\author{Lin Tao\\Independent Researcher, Shanghai, China\\\href{https://orcid.org/0009-0004-1291-515X}{ORCID 0009-0004-1291-515X}}
\date{25 December 2026\quad Public research draft (Rev. 1)}
\begin{document}
\maketitle
\begin{abstract}
We separate the weak-coupling threshold singularity of the normalized sinh--Gordon minimal two-particle form factor from a uniformly analytic remainder. In the convention $a=\pi\min(B,1-B)$, we prove $F_a(\theta)=\theta/(\theta+ia)\exp R_a(\theta)$ with $R_a=O(a)$ uniformly on the real line and every fixed sufficiently narrow complex strip after removing the rational factor. Its first variation is uniform, with real part $\operatorname{Re}\partial_a R_0(\theta)=(1+\theta/\sinh\theta)/\pi$. Consequently the first coupled spectral variation of $|F_a|^2$ contains a negative threshold atom in addition to the ordinary continuous derivative: it is $2(1+\theta/\sinh\theta)\dd\theta/\pi-\pi\delta_0$ on the full relative-rapidity line. The result gives a sharp two-variable threshold crossover and the correction to time-smeared two-particle spectral norms. It is not a claim of a new nonrelativistic scattering limit or a full interacting quantum energy inequality. We also give an exact weighted Watson gauge reduction, with a capacitary criterion on the form core: weight asymmetry alone is not the global spectral-gap criterion. The argument requires no modular-nuclearity estimate or matrix scattering rigidity.
\end{abstract}

\section{Scope and established input}
For diagonal elastic sinh--Gordon scattering with fixed physical mass $m>0$, set
\[
 S_B(v)=\frac{\sinh v-i\sin(\pi B)}{\sinh v+i\sin(\pi B)},\qquad
 0<B<1,\quad a=\pi\min(B,1-B)\in(0,\pi/2].
\]
We use the normalization $F_a(i\pi)=1$ of the minimal form factor. The exact form-factor construction of Fring, Mussardo and Simonetti \cite{FMS} and the nonrelativistic sinh--Gordon/Lieb--Liniger form-factor limit studied by Kormos, Mussardo and Pozsgay \cite{KMP} are established input. Their coupling conventions can differ by a factor of two; our $B$ is the parameter in the displayed scattering amplitude. We do not claim the familiar contact-scattering profile as a new nonrelativistic limit. The main question here is whether a uniform analytic remainder can be proved on the entire real rapidity line, and whether differentiating the \emph{spectral measure}, rather than its pointwise density away from threshold, gives the same answer. It does not. We further distinguish exact Watson exchange with general asymmetric weights from a uniform pointwise derivative inequality.

The standard integral representation of the normalized minimal solution in the physical strip is
\begin{equation}
 F_a(z)=\exp\left[\int_0^\infty \frac{g_a(t)}{t\sinh(\pi t)}
                 (1-\cos(t(i\pi-z)))\dd t\right],\qquad
 g_a(t)=1-\frac{\cosh((\pi/2-a)t)}{\cosh(\pi t/2)} .
 \label{standard}
\end{equation}
This follows also from the usual product of three hyperbolic sines in the integral exponent with $2B$ in the conventional $(0,2)$ parameter: $g_a=2\sinh(at/2)\sinh((\pi-a)t/2)/\cosh(\pi t/2)$. The normalization at $i\pi$ is immediate. The integral is absolutely convergent for $0<\operatorname{Im}z<2\pi$ locally uniformly. Real rapidities away from zero are its boundary values. No approximation of the input scattering function is made.

\section{Rational threshold factor and uniform remainder}
\begin{theorem}[Uniform meromorphic factorization near the weak-coupling boundary]
For every $a\in(0,\pi/2]$ the form factor on the real axis, and by analytic continuation in the neighborhood described below, is
\begin{equation}
 F_a(z)=\frac{z}{z+ia}\exp R_a(z),
 \label{factor}
\end{equation}
where
\begin{align}
 R_a(z)&=C_a+\int_0^\infty \frac{q_a(t)-e^{-at}}{t} e^{izt}\dd t
       -\int_0^\infty \frac{2g_a(t)}{t(e^{2\pi t}-1)}\cos(zt)\dd t ,
 \label{remainder}\\
 C_a&=\int_0^\infty\frac{g_a(t)}{t\sinh(\pi t)}\dd t,\qquad
 q_a=1-g_a .
\end{align}
For every fixed $0\le b<\pi/2$, $R_a$ is holomorphic on an open strip containing $|\operatorname{Im}z|\le b$. Uniformly on this strip and for all $0<a\le\pi/2$,
\begin{equation}
 |R_a(z)|\le C_b a,\qquad R_a(z)=a R_1(z)+O_b(a^2)
 \label{deriv}
\end{equation}
with an $a$-independent holomorphic function $R_1$. On the real axis,
\begin{equation}
 \operatorname{Re}R_1(v)=\frac1\pi\left(1+\frac{v}{\sinh v}\right),
 \qquad v/\sinh v=1\text{ at }v=0 .
 \label{firstreal}
\end{equation}
In particular, for all real $v$ and $a>0$ in this range,
\[
 e^{-C_0 a}\frac{|v|}{\sqrt{v^2+a^2}}\le |F_a(v)|
   \le e^{C_0 a}\frac{|v|}{\sqrt{v^2+a^2}} .
\]
After the rational factor is removed, the strip width and holomorphic estimates do not collapse as $a\downarrow0$.
\end{theorem}
\begin{proof}
For $0<\operatorname{Im}z<\pi/2$, expand the cosine in (\ref{standard}) to obtain
\[
 \log F_a(z)=C_a-\int_0^\infty\frac{g_a(t)}t e^{izt}\dd t
                -\int_0^\infty\frac{2g_a(t)}{t(e^{2\pi t}-1)}\cos(zt)\dd t.
\]
All integrals converge absolutely in this open substrip. The first oscillatory integral decomposes by $g_a=(1-e^{-at})-(q_a-e^{-at})$. Since $\operatorname{Re}(-iz)>0$, the integral
$\int_0^\infty(1-e^{-at})e^{izt}\dd t/t=\log((a-iz)/(-iz))$
is the elementary complex Frullani identity (or integrate its $a$ derivative from zero). Its negative exponential is $z/(z+ia)$. This establishes (\ref{factor}) there, without using a conditionally convergent subtraction at real $v=0$.

For the remainder note the exact identities and bounds, writing $c=\pi/2$:
\begin{align*}
 0\le g_a(t)&=\int_0^a \frac{t\sinh((c-s)t)}{\cosh(ct)}\dd s
                  \le a t\tanh(ct),\\
 q_a(t)-e^{-at}&=\frac{2e^{-\pi t}\sinh(at)}{1+e^{-\pi t}}
             \le 2at\,e^{-(\pi-a)t}.
\end{align*}
Consequently $|R_a(z)|/a$ is bounded by the sum of three integrals with integrands respectively $\tanh(ct)/\sinh(\pi t)$, $2e^{-(\pi/2-b)t}$, and $2\tanh(ct)e^{bt}/(e^{2\pi t}-1)$. They are integrable at zero and infinity for $b<\pi/2$. Holomorphy follows from uniform domination on compact substrips. The same reasoning with extra powers of $t$ gives bounds for any fixed number of $z$ derivatives. Two derivatives in $a$ of the original kernels have integrable majorants (use $|\partial_a^2g_a|\le t^2$ and $|\partial_a^2(q_a-e^{-at})|\le2t^2 e^{-(\pi-a)t}$). Thus the claimed uniform Taylor expansion follows by Taylor's integral remainder. The representation includes the continuous boundary value at zero and the meromorphic continuation below the real axis; the rational factor accounts precisely for the nearby simple pole and zero in this strip.

Differentiating at $a=0$ gives
\[
 R_1(z)=\int_0^\infty\frac{\tanh(ct)}{\sinh(\pi t)}\dd t
 +\int_0^\infty(1-\tanh(ct))e^{izt}\dd t
 -\int_0^\infty\frac{2\tanh(ct)}{e^{2\pi t}-1}\cos(zt)\dd t .
\]
The first integral equals $1/(2c)=1/\pi$ since $\tanh(ct)/\sinh(2ct)=1/(2\cosh^2(ct))$. On the real axis the two remaining real integrands combine using
$1-\tanh(ct)\coth(2ct)=\tfrac12\operatorname{sech}^2(ct)$.
The elementary Fourier transform of $\operatorname{sech}^2$ (obtained by shifting a contour through its second-order pole, or from the beta integral) yields
$\frac12\int_0^\infty\operatorname{sech}^2(ct)\cos(vt)\dd t=v/(\pi\sinh v)$, proving (\ref{firstreal}). All estimates apply to $a=\pi/2$ by continuity on the specified narrower strips. The real two-sided bound follows by taking absolute values in (\ref{factor}).
\end{proof}

In particular $F_a(ax)\to x/(x+i)$ uniformly for all real $x$ in absolute error $O(a)$, with a uniform relative multiplier estimate also outside bounded $x$. This is consistent with the established nonrelativistic contact-interaction form-factor limit, but the uniform strip estimate and the differentiated spectral conclusion below use the actual relativistic form factor, not a replacement by the contact model.

\section{Spectral derivative and the threshold atom}
\begin{theorem}[Weak first variation and crossover]
As $a\downarrow0$, on the full relative-rapidity line,
\begin{equation}
 \frac{|F_a(v)|^2-1}{a}\dd v
 \ \longrightarrow\
 \frac{2}{\pi}\left(1+\frac{v}{\sinh v}\right)\dd v-\pi\delta_0
 \label{measure}
\end{equation}
in distributions and against every integrable continuous bounded test. The convergence in the latter statement holds whenever the test is continuous at zero and bounded with finite $L^1$ norm. For nonnegative such $w$,
\[
 \lim_{a\downarrow0}\frac1a\int w(v)\bigl||F_a(v)|^2-1\bigr|\dd v
 =\frac{2}{\pi}\int w(v)\left(1+\frac{v}{\sinh v}\right)\dd v+\pi w(0).
\]
In invariant mass $s=4m^2\cosh^2(v/2)$, $v\ge0$, define
\[
 \dd\rho_a(s)=\frac{|F_a(v(s))|^2}{\sqrt{s(s-4m^2)}}\dd s,
 \qquad s>4m^2 .
\]
Up to an overall normalization this is the two-particle invariant spectral measure of a scalar seed with constant normalized polynomial factor. For fixed $x>0$,
\[
 \frac{\rho_a'(4m^2+m^2 a^2x)}{\rho_0'(4m^2+m^2a^2x)}
 \longrightarrow\frac{x}{1+x}
\]
locally uniformly in $x\ge0$ when the density ratio is defined by continuity at zero. The weak derivative of the invariant measure on $[4m^2,\infty)$ is
\begin{equation}
 \frac{\rho_a-\rho_0}{a}
 \ \rightharpoonup\
 \frac{2}{\pi}\left(1+\frac{v(s)}{\sinh v(s)}\right)\rho_0
       -\frac\pi2\delta_{4m^2}.
 \label{invariant}
\end{equation}
The atom is a signed first variation, not a physical isolated particle or a negative spectral density at any positive coupling.
\end{theorem}
\begin{proof}
Write uniformly on the real line
\[
 \frac{|F_a(v)|^2-1}a
 =\frac{v^2}{v^2+a^2}\left(2\operatorname{Re}R_1(v)+O(a)\right)
   -\frac{a}{v^2+a^2}.
\]
The first term is uniformly bounded and converges almost everywhere to the continuous derivative in (\ref{measure}). The second is the negative Cauchy approximation to $\pi\delta_0$. Dominated convergence for the first term and the usual approximate-identity proof for the second give the stated test class. For the total-variation formula, triangle inequality gives the upper bound. For a fixed small neighborhood of zero, the bounded continuous term contributes at most the integral of a bounded function times $w$ there; away from the neighborhood the Cauchy kernel contributes $o(1)$ in $L^1(w\dd v)$. The corresponding reverse triangle bounds on the two regions and then shrinking the neighborhood yield the lower bound. Here $2\operatorname{Re}R_1$ is positive everywhere.

The change of variables gives $\dd s/\dd v=2m^2\sinh v=\sqrt{s(s-4m^2)}$ for positive $v$. Near threshold $v^2=(s-4m^2)/m^2+O(((s-4m^2)/m^2)^2)$, and the ratio statement follows from (\ref{factor}) and the uniform remainder. Half of the approximate-identity mass lies on $v\ge0$, so its pushforward gives $\pi/2$ times the threshold atom, completing (\ref{invariant}).
\end{proof}

For a physical illustration retain precisely the normalized two-particle stress-tensor seed of the known sinh--Gordon form-factor solution \cite{FMS}, namely (in a convention with rapidity states of delta normalization and trace normalization $2\pi m^2$)
$F_2^{T_{00}}(\theta_1,\theta_2)/(2\pi)=-m^2\sinh^2 u\,F_a(v)$, with $u=(\theta_1+\theta_2)/2$, $v=\theta_1-\theta_2$. Equivalently the following calculation is a statement about this specified vacuum--two-particle seed. For a real Schwartz time test $g$, the squared vacuum--two-particle kernel norm in the stated normalization is
\[
 \mathcal N_a^2=\frac{m^4}{2}\int_{\R^2}
 |\widehat{g^2}(2m\cosh u\cosh(v/2))|^2\sinh^4u\,|F_a(v)|^2\dd u\dd v .
\]
The factor $1/2$ is from the normalized $1/\sqrt{2!}$ vacuum--two-particle pairing. With wavefunctions in the conjugate exchange convention of the annihilation functional, the norm is attained by its normalized conjugate kernel. Independently of this choice of state parametrization, the displayed integral is the squared two-particle spectral norm of the specified seed; no additional local-operator construction is assumed. The kinematic weight is strongly integrable by Schwartz decay. Put
$w(v)=\int |\widehat{g^2}(2m\cosh u\cosh(v/2))|^2\sinh^4u\dd u$.
It is bounded continuous and integrable. Equation (\ref{measure}) therefore gives
\[
 \lim_{a\downarrow0}\frac{\mathcal N_a^2-\mathcal N_0^2}{a}
 =\frac{m^4}{2}\left[\frac{2}{\pi}\int w(v)
           (1+v/\sinh v)\dd v-\pi w(0)\right].
\]
The term at $v=0$ would be entirely missed by differentiating the nonzero-rapidity density. Depending on the prescribed test, its sign must be compared with the positive continuous contribution; there is no universal sign inferred from the isolated threshold contribution. No statement is made about two-particle diagonal energy, full Fock-space QEI, or convergence of higher form-factor sectors. One-particle QEIs in integrable models concern different data \cite{BC}.

\section{An exact weighted Watson comparison}
The mere existence of the minimal solution does not produce a global unweighted spectral gap. We give a precise core-level criterion for asymmetric weights, separately from analytic form-factor assumptions. For a fixed center-of-mass coordinate suppress $u$ and put $w_+(v)=w(v)$, $w_-(v)=w(-v)$ for $v>0$. Assume the weights are positive, locally bounded with locally bounded inverses on the open half-line, and $\varphi$ real smooth, with $S(v)=-e^{i\delta(v)}$, $\delta'=\varphi$, $\delta(0)=0$. The exact Watson condition is $F(-v)=S(-v)F(v)$ for $v>0$. Use the form core supported away from zero and infinity on $v>0$ and its closure in the ensuing norm; no claim about an extra maximal-domain boundary condition at zero is imposed. The rapidity derivative is with respect to $v$. Set
\[
 W=w_++w_-,\quad \omega=\frac{w_-}{W},\quad
 V=\frac{w_+w_-}{W}\varphi^2,\quad \dd\mu=W\varphi^2\dd v.
\]
Write $F(v)=\exp(i\int_{v_*}^v\omega(s)\varphi(s)\dd s) h(v)$ on $v>0$ with any fixed $v_*>0$. A direct calculation, pairing positive and negative branches, gives the exact identities
\begin{align*}
 \int_\R w|F'|^2\dd v
 &=\int_0^\infty\left(w_+|F'|^2+w_-|F'-i\varphi F|^2\right)\dd v\\
 &=\int_0^\infty(W|h'|^2+V|h|^2)\dd v=:\mathcal E(h),\\
 \int_\R w\varphi^2|F|^2\dd v&=\int_0^\infty |h|^2\dd\mu.
\end{align*}
The first line follows by differentiating the reflected Watson condition (the overall sign of the derivative disappears under absolute value). The second follows by completing the square. The gauge is a locally absolutely continuous phase that leaves the amplitude unchanged. For symmetric weights the phase is the familiar half-phase and $V=W\varphi^2/4$. For asymmetric weights the algebraic constant is $w_+w_-/(w_++w_-)^2$, but global coercivity can be strictly stronger because of the derivative term.

One exact test for global coercivity is a one-dimensional capacity comparison. Define
\[
 \operatorname{Cap}(K)=\inf\{\mathcal E(h):h\text{ compactly supported in }(0,\infty),
 \ h\text{ locally Lipschitz},\ h\ge1\text{ on }K\},
\]
where $K\subset(0,\infty)$ is compact and $h$ may be taken real nonnegative. Then a finite constant $C$ with $\int |h|^2\dd\mu\le C\mathcal E(h)$ on the compact form core exists if and only if some $C_K<\infty$ works uniformly in $K$ in
\begin{equation}
 \mu(K)\le C_K\operatorname{Cap}(K).
 \label{capacity}
\end{equation}
This is the classical capacitary form of the weighted Sobolev criterion, here applied to the exact Watson gauge, rather than a new general capacity theorem. For completeness, necessity follows by testing functions admissible for a compact $K$. For sufficiency replace $h$ by $|h|$ (the energy does not increase), put $K_j=\{|h|\ge2^j\}$ and use $h_j=\min(1,2^{1-j}(|h|-2^{j-1})_+)$. Then
\[\int |h|^2\dd\mu\le\sum_j4^{j+1}\mu(K_j)\le C_K\sum_j4^{j+1}\mathcal E(h_j).\]
The derivative terms are supported on disjoint dyadic shells and their weighted sum is at most $16\int W|h'|^2$. At each point the potential terms satisfy $\sum_j4^{j+1}|h_j|^2\le 22|h|^2$ by a geometric series and at most one partial shell. This proves sufficiency with a finite absolute factor. Local boundedness ensures that Lipschitz truncations and smooth-core approximation lie in the form closure. A uniform version across center coordinates follows by applying the inequality on almost every fiber with a common constant. No $u$ derivative is used.

For instance $w(v)=e^{\beta v}$, $\beta>0$, has vanishing infimum of the negative-to-positive branch ratio, yet its positive-branch derivative term alone obeys $\int_0^\infty e^{\beta v}|F'|^2\ge\beta^2/4\int e^{\beta v}|F|^2$ on compact tests by conjugating with $e^{\beta v/2}$ and integrating the cross term. The denominator on the full line is at most $2\|\varphi\|_\infty^2$ times that positive-branch norm. Conversely an actual single asymmetric weight with no global bound can be built when $\varphi$ is the strictly positive sinh--Gordon derivative. Choose a sequence of disjoint bounded positive intervals with inner plateaux, escape to infinity, and on each large interval use $w_+=1$ on the inner plateau, $w_+=\epsilon_j$ outside it, and $w_-=\epsilon_j$ throughout. Set both weights to one away from these large intervals. They and their inverses are locally bounded. Use a compact $F$ equal to one on the plateau, with derivative supported in outer margins, and extend by Watson exchange. The derivative energy is $O(\epsilon_j)$ with constants for fixed interval and bump widths and bounded $\varphi$. The denominator is bounded below by the positive plateau integral of $\varphi^2$. Choose each $\epsilon_j$ smaller than $1/j$ times that integral. The Rayleigh quotients go to zero even for this single weight. Smooth transitions may be inserted in regions where the positive test derivative is zero. This shows why the global question is not decided by the pointwise asymmetry ratio alone. The capacity criterion pertains to the specified form core and exact Watson condition; it does not prove additional strip-analytic control of arbitrary approximate Watson residuals.

\section{Conclusions}
The full coupling-uniform factorization resolves the deficit of a crude coupling-dependent real-axis bound: it isolates the entire near-threshold pole/zero factor and preserves a fixed analytic strip for the remainder. The sharp first spectral variation contains a threshold atom not seen by pointwise differentiation even at positive separation from threshold. This gives explicit corrections for integrated physical two-particle seed records and a capacity-based interpretation of asymmetric Watson comparisons. The work is limited to these two-particle results. It makes no assertion about full interacting wedge modular-nuclearity constants, all-particle quantum energy inequalities, matrix-valued $O(3)$ scattering rigidity, or an independent new derivation of the established sinh--Gordon form factors.

\paragraph{Data availability.} No new empirical data are used. The manuscript source and illustrative diagnostic code accompany the paper.
\paragraph{AI disclosure.} This work was developed under the author's direction with extensive assistance from generative AI in mathematical research and manuscript preparation. The AI assistant contributed to the mathematical arguments and drafted most of the manuscript.

\end{document}